\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,needspace}
\usepackage[a4paper,textwidth=165mm,textheight=252mm,centering,
            headheight=14pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[unicode=true,hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{
 pdftitle={A sharp bound for a tiling problem of Erdos and Graham},
 pdfauthor={Guoqing Wang, Jun Yue and Xiangneng Zeng},
 pdfsubject={The growth of tiling orders of a fixed planar convex body},
 pdfkeywords={tiling orders, rep-tiles, convex polygons, squarefree integers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ord}{\mathcal N}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\title[A tiling problem of Erd\H{o}s and Graham]{A sharp bound for a tiling problem of Erd\H{o}s and Graham}
\author[G. Wang]{Guoqing Wang\textsuperscript{1}}
\author[J. Yue]{Jun Yue\textsuperscript{1}}
\author[X. Zeng]{Xiangneng Zeng\textsuperscript{2}}
\date{}

\newcommand{\contactemail}[1]{\href{mailto:#1}{#1}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \vskip 6pt
  \author@andify\authors
  {\normalsize\scshape\authors\par}
  \vskip 6pt
  \footnotesize
  \textsuperscript{1}School of Mathematical Sciences, Tiangong University, Tianjin 300387, P.R. China\par
  \textsuperscript{2}Sino-French Institute of Nuclear Engineering and Technology,\\
  Sun Yat-Sen University, Guangzhou 510275, P.R. China\par
  \vskip 4pt
  \contactemail{gqwang1979@aliyun.com}\quad
  \contactemail{yuejun06@126.com}\quad
  \contactemail{zengxneng@mail.sysu.edu.cn}\par
  \endgroup
}
\makeatother

\makeatletter
\renewenvironment{abstract}{%
  \global\setbox\abstractbox=\vtop\bgroup
  \@parboxrestore\normalfont\normalsize
  \vskip 4pt
  \noindent\textsf{\bfseries\abstractname}\par\nobreak
  \vskip 3pt
  \fontsize{10.5}{13.3}\selectfont
  \noindent\ignorespaces
}{%
  \par
  \small
  \def\and{\unskip\nobreak\hspace{.4em}\(\cdot\)\hspace{.4em}\ignorespaces}%
  \vskip .8\baselineskip
  \noindent\textsf{\bfseries Keywords}\enspace\@keywords\par
  \vskip .45\baselineskip
  \noindent\textsf{\bfseries Mathematics Subject Classification (2020)}\enspace\@subjclass\par
  \egroup
  \global\let\@keywords\@empty
  \global\let\@subjclass\@empty
}
\makeatother

\begin{document}

\begin{abstract}
An integer $n>1$ is a tiling order of a planar convex body $K$ if $K$ can be tiled by $n$ congruent pieces, each similar to $K$. Erd\H{o}s and Graham asked whether the tiling orders $n_1(K)<n_2(K)<\cdots$ of a fixed $K$ can satisfy $n_k(K)=o(k^2)$. In this paper, we answer this question in the negative. More precisely, we prove that
\[
 n_k(K)\ge n_k(R)\ge (6-4\sqrt2)(k+1)^2
\]
for every $K$ admitting a tiling order and every $k\ge1$, where $R$ is the $1\times\sqrt2$ rectangle. The constant $6-4\sqrt2$ is best possible. Our proof is elementary and avoids the classification of convex rep-tiles.
\end{abstract}

\maketitle
\vspace{-1em}

\section{Introduction}

A \emph{planar convex body} is a compact convex subset of the plane with nonempty interior. An integer $n>1$ is a \emph{tiling order} of such a body $K$ if $K$ is the union of $n$ congruent tiles with pairwise disjoint interiors, each similar to $K$. Reflections are allowed. Write $\ord(K)$ for the set of all tiling orders of $K$. If $\ord(K)\ne\varnothing$, we call $K$ a \emph{rep-tile}. Iterating a tiling of order $n$ gives a tiling of order $n^j$ for every integer $j\ge1$, so $\ord(K)$ is infinite whenever it is nonempty. For a rep-tile $K$ and an integer $k\ge1$, let $n_k(K)$ denote the $k$th smallest element of $\ord(K)$.

Every integer $n>1$ is a tiling order of some rectangle. Indeed, a $1\times\sqrt n$ rectangle splits into $n$ congruent strips of width $1/\sqrt n$, each similar to the original rectangle. In 1975, Erd\H{o}s and Graham~\cite{EG} asked how slowly the tiling orders of a \emph{fixed} body can grow. They posed the following question in terms of closed convex curves. We state it in terms of the convex bodies they enclose.

\begin{problem}\label{prob:EG}
Does there exist a planar convex body $K$ with $\ord(K)\ne\varnothing$ such that $n_k(K)=o(k^2)$ as $k\to\infty$?
\end{problem}

The answer is negative. In fact, the $1\times\sqrt2$ rectangle minimizes the $k$th tiling order for~every~$k\ge1$.

\begin{theorem}\label{thm:main}
Let $R$ be the $1\times\sqrt2$ rectangle. For every planar convex body $K$ with $\ord(K)\ne\varnothing$ and every integer $k\ge1$,
\[
 n_k(K)\ge n_k(R)\ge (6-4\sqrt2)(k+1)^2.
\]
The tiling orders of $R$ are precisely the squares of integers greater than one and twice the squares of positive integers. Moreover, $n_k(R)/(k+1)^2\to6-4\sqrt2$ as $k\to\infty$.
\end{theorem}

\begin{remark}
It follows from results of Laczkovich~\cite{L95,L23} that every planar convex rep-tile is a triangle, a parallelogram or a trapezoid with exactly one pair of parallel sides. In the last case, Heo~\cite{Heo} proved that the length of each base is a rational linear combination of the lengths of the two legs. Thus in every case the side lengths span a vector space of dimension at most three over $\Q$. Together with the length identity in~\eqref{eq:boundary}, this bound yields Theorem~\ref{thm:main} by elementary linear algebra and counting.

To the best of our knowledge, this sharp answer to the question of Erd\H{o}s and Graham has not previously been stated explicitly. Our proof is self-contained. We obtain the dimension bound directly by combining a comparison of boundary angles with an extremal argument, without using the classification of convex rep-tiles.
\end{remark}

\Needspace{10\baselineskip}
\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{lemma}\label{lem:span}
Let $K$ be a planar convex body admitting a tiling order. Then $K$ is a polygon, and the vector space $V$ spanned over $\Q$ by its side lengths has dimension at most three.
\end{lemma}

\begin{proof}
Although the polygonality of $K$ follows from a theorem of Laczkovich~\cite{L95}, we include a short proof for completeness. Fix a tiling of $K$ of order $n$ and a point $x\in\operatorname{int}K$. Comparing areas shows that the tiles have scale factor $1/\sqrt n$. Choose a positive integer $h$ large enough that after $h$ iterations the tile diameter $n^{-h/2}\operatorname{diam}K$ is less than $\operatorname{dist}(x,\partial K)$. Any tile $T$ containing $x$ then lies entirely in $\operatorname{int}K$. Every point of $\partial T$ is a limit of points in $K\setminus T$ and hence belongs to the closed union of the other tiles. Conversely, since the tiles have disjoint interiors and each is the closure of its interior, every other tile meets $T$ only in $\partial T$, if at all. Each nonempty intersection is compact and convex, hence a point or a segment. Thus $\partial T$ is a finite union of points and segments, so $T$ and $K$ are polygons.

Let $\mathcal S(K)$ denote the set of sides of $K$, where a side is a maximal line segment contained in $\partial K$. For $s\in\mathcal S(K)$, let $\ell(s)$ be its length and $\sigma(s)$ the sum of the interior angles at its endpoints. Suppose that for some $t>0$ the dilate $tK$ is tiled by congruent copies of $K$. For each side $s$ of $K$, let $ts$ denote the corresponding side of $tK$. The supporting line of $ts$ meets each tile in a vertex, an entire side or the empty set. The tile sides on this line cover $ts$, since their union is closed in $ts$ and misses at most finitely many points. No two overlap in a segment of positive length, since the tiles lie on the same side of the line and have disjoint interiors.

Let $s_1,\ldots,s_m\in\mathcal S(K)$ be the sides of $K$ corresponding to the successive tile sides along $ts$, with repetitions allowed. At each of the $m-1$ interior junctions, the two adjacent tile angles sum to at most $\pi$ because the tiles have disjoint interiors and lie on the same side of the supporting line. At each endpoint of $ts$, the angle of the tile whose side ends there is at most the corresponding interior angle of $tK$. Summing the lengths and the endpoint angles separately gives
\begin{equation}\label{eq:boundary}
 \sum_{i=1}^m\ell(s_i)=t\ell(s),\qquad
 \sum_{i=1}^m\sigma(s_i)\le(m-1)\pi+\sigma(s).
\end{equation}

We claim that the lengths of the sides $s$ with $\sigma(s)\le\pi$ span $V$. Otherwise, some nonzero $\Q$-linear functional $f:V\to\Q$ vanishes on all these lengths. Since the side lengths span $V$, we may replace $f$ by $-f$ if necessary to ensure that
\[
 M=\max_{s\in\mathcal S(K)}\frac{f(\ell(s))}{\ell(s)}>0.
\]
Among the sides attaining this maximum, choose $s$ with $\sigma(s)$ minimal.

Iterating the original tiling $2j$ times and rescaling gives a tiling of $n^jK$ by congruent copies of $K$. Choose a positive integer $j$ such that $n^j\ell(s)>\operatorname{diam}K$ and put $t=n^j$. Then $m\ge2$, since no single tile side can cover $ts$. As $t$ is an integer, applying $f$ to the length identity in~\eqref{eq:boundary} gives
\[
 Mt\ell(s)=t f(\ell(s))=\sum_{i=1}^m f(\ell(s_i))
 \le M\sum_{i=1}^m\ell(s_i)=Mt\ell(s).
\]
Equality holds in each inequality $f(\ell(s_i))\le M\ell(s_i)$. Thus each $s_i$ attains $M$, so $\sigma(s_i)\ge\sigma(s)$ by the choice of $s$. By~\eqref{eq:boundary}, $m\sigma(s)\le(m-1)\pi+\sigma(s)$. Since $m\ge2$, this gives $\sigma(s)\le\pi$. Hence $f(\ell(s))=0$, contrary to $f(\ell(s))=M\ell(s)>0$.

For each side $s$ with $\sigma(s)\le\pi$, the exterior angles at its endpoints sum to at least $\pi$. Summing over all sides counts each exterior angle twice, giving $4\pi$. Hence at most four sides satisfy $\sigma(s)\le\pi$. If there are at most three, the claim gives $\dim_{\Q}V\le3$. If there are four, positivity of the exterior angles forces these to be all the sides of $K$, with $\sigma(s)=\pi$ for each. Consecutive interior angles are then supplementary, so $K$ is a parallelogram and has at most two distinct side lengths. Thus $\dim_{\Q}V\le2$ in this case.
\end{proof}

\Needspace{10\baselineskip}
Recall that the \emph{squarefree part} of a positive integer $n$ is the unique squarefree positive integer $q$ such that $n=qm^2$ for some positive integer $m$.

\begin{lemma}\label{lem:part}
All nonsquare tiling orders of a planar convex body $K$ have the same squarefree part.
\end{lemma}

\begin{proof}
Let $n$ be a nonsquare tiling order of $K$, and let $V$ be the vector space spanned over $\Q$ by the side lengths of $K$. For any $u\in\ord(K)$, rescaling a tiling of order $u$ gives a tiling of $\sqrt u\,K$ by congruent copies of $K$. Applying~\eqref{eq:boundary} with $t=\sqrt u$ shows that $\sqrt u\,\ell(s)\in V$ for each side $s$ of $K$. Since the side lengths span $V$, we~have~$\sqrt u\,V\subseteq V$.
In particular, the map $L:V\to V$ defined by $L(v)=\sqrt n\,v$ is $\Q$-linear and satisfies $L^2=nI$. Taking determinants gives $(\det L)^2=n^r$, where $r=\dim_{\Q}V$. Since $n$ is not a square, some prime occurs in its factorization to an odd power. Its exponent in $n^r$ is even because $\det L$ is rational. Thus $r$ is even. As $1\le r\le3$ by Lemma~\ref{lem:span}, it follows that $r=2$.

Fix a side length $\ell$ of $K$. Since $\sqrt n$ is irrational, $\ell$ and $\ell\sqrt n$ are linearly independent over $\Q$ and hence form a basis of $V$. For any other nonsquare tiling order $u$, expressing $\ell\sqrt u$ in this basis and dividing by $\ell$ gives $\sqrt u=a+b\sqrt n$ with $a,b\in\Q$. Here $b\ne0$ because $u$ is not a square. Squaring gives $u=a^2+b^2n+2ab\sqrt n$. Since $u$ is rational, we must have $ab=0$ and hence $a=0$. Thus $u/n=b^2$, so the exponents of each prime in $u$ and $n$ have the same parity. This proves that $u$ and $n$ have the same squarefree part.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each real number $X\ge1$, let $A_K(X)=|\ord(K)\cap[1,X]|$. Since $1\notin\ord(K)$, at most $\fl{\sqrt X}-1$ of the orders counted by $A_K(X)$ are squares. If $K$ has a nonsquare tiling order, Lemma~\ref{lem:part} shows that all nonsquare orders are of the form $qm^2$ for a single squarefree integer $q\ge2$. The number of such orders up to $X$ is at most $\fl{\sqrt{X/q}}\le\fl{\sqrt{X/2}}$. In either case,
\[
 A_K(X)\le\fl{\sqrt X}+\fl{\sqrt{X/2}}-1.
\]

An $m\times m$ grid on $R$ gives a tiling of order $m^2$ for every $m\ge2$. The segment joining the midpoints of the longer sides divides $R$ into two congruent rectangles, each similar to $R$. Subdividing each of them into an $m\times m$ grid gives a tiling of order $2m^2$ for every $m\ge1$. The two families are disjoint, and their combined count attains the upper bound for every $X\ge1$. Hence they exhaust $\ord(R)$. In particular, $A_K(X)\le A_R(X)$ for every $X\ge1$. At $X=n_k(K)$ this gives $A_R(X)\ge k$, so $n_k(R)\le n_k(K)$.

Setting $N=n_k(R)$ in the exact formula for $A_R$ now gives
\[
 k+1=\fl{\sqrt N}+\fl{\sqrt{N/2}}
 \le (1+1/\sqrt2)\sqrt N<k+3.
\]
Dividing through by $k+1$ and using $(1+1/\sqrt2)^{-2}=6-4\sqrt2$, we obtain both the lower bound and the stated limit. The limit shows that the constant $6-4\sqrt2$ is best possible.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model to assist with mathematical exploration, verification of arguments, organization, and language editing. The authors take responsibility for all mathematical statements, proofs, references, and the final text.

\end{document}